\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={A three-replica bound for predicting overlaps in Gaussian spin glasses},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, Ghirlanda-Guerra identities, beta distribution, convex order, link overlap}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\F}{\mathcal F}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Beta}{Beta}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries A three-replica bound for predicting overlaps\\in Gaussian spin glasses}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25124289}}
\begin{document}
\maketitle
\begin{abstract}
In a finite Ising spin glass with independent centered Gaussian couplings, observe several equilibrium samples without seeing the couplings. For any function of the overlap with the first sample, a discrepancy defined by the joint law of three samples bounds the mean squared error of the Ghirlanda--Guerra prediction of the conditional mean, for every sample size. For a nontrivial overlap event, its probability given the couplings and the first sample is dominated in convex order by a beta random variable. We prove a sharp form of this comparison by localization. For weighted link overlaps a Gaussian score identity gives a subgaussian bound on the supremum of the scaled errors over all sample sizes. It also compares a sum of squared thermal covariances with the variance across disorder of a sum of squared bond expectations. This gives a test for absence of site order in two dimensions.
\end{abstract}

\section{A prediction from the first replicas}

Let $G=(V,E)$ be a finite simple graph with independent standard Gaussian couplings $J_e$. Given $J$, draw replicas $\sigma^1,\sigma^2,\ldots$ independently from the same law
\[
 \mu_J(\sigma)=Z(J)^{-1}\exp\Big(\beta\sum_{e\in E}J_e X_e(\sigma)\Big),
 \qquad X_{ij}(\sigma)=\sigma_i\sigma_j,\qquad \sigma\in\{-1,1\}^V ,
\]
where $0<\beta<\infty$. Use $\av{\cdot}$ for expectation at fixed disorder and $\E$ for expectation over all remaining randomness. Set $\F_n=\sigma(\sigma^1,\ldots,\sigma^n)$. It reveals every spin of the first $n$ replicas but leaves the disorder hidden.

Fix any real function $h$ on $\{-1,1\}^V$. With products of spin configurations taken site by site, write
\[
 H_{ij}=h(\sigma^i\sigma^j),\qquad b=\E H_{12},\qquad
 d=\Var(H_{12})-2\Cov(H_{12},H_{13}).
\]
Thus $h$ can test a single event, average a collection of bond products, or depend on the full overlap pattern. Suppose the population mean $b$ is known. Compare the Ghirlanda--Guerra prediction $L_n$ with the conditional mean $M_n$
\[
 L_n=\frac{b+\sum_{j=2}^n H_{1j}}{n},\qquad
 M_n=\E[H_{1,n+1}\mid\F_n].
\]
For $n=2$ the discrepancy $d/2$ is exactly $\E[(L_2-M_2)(H_{12}-b)]$.

\begin{theorem}\label{th:main}
We have $d\ge0$. For every $n\ge1$,
\begin{equation}\label{eq:prediction}
 \E(M_n-L_n)^2\le \frac{n-1}{n^2}\,d .
\end{equation}
\end{theorem}

Along a sequence of systems with uniformly bounded tests, $d\to0$ is therefore equivalent to $M_2-L_2\to0$ in mean square, and implies the same convergence uniformly in $n$. For any $\F_n$-measurable $Y$ with $\E Y^2\le1$, this controls the error in replacing $\E[Y H_{1,n+1}]$ by $\E[Y L_n]$. The conclusion concerns the same $h$ used to measure $d$. One needs separate control to change the test, even to a nonlinear function of a link overlap.

For event indicators write $F$ for the probability of success on a new replica relative to the first, given $J,\sigma^1$. If $0<b<1$, then $d=b(1-b)-2\Var F$. We show that $F$ is dominated in convex order by $\Beta(b,1-b)$. This bounds every convex average, including the second moment that gives $d\ge0$. As $d$ tends to zero, each fixed number of binary observations approaches the corresponding beta mixture in total variation. Theorem~\ref{th:beta} gives the general comparison, including the case of more observed replicas.

For weighted sums of products of the form $X_e(\sigma^1)X_e(\sigma^2)$, Section~\ref{sec:link} bounds the prediction error at every temperature. On free two-dimensional squares, consider the sum of squared bond expectations in a window of side $3s$. If its disorder variance averaged over window locations is $O(s^2\log^3 s)$ along a sequence of growing widths after the volume limit superior, the mean squared site overlap tends to zero. Corollary~\ref{cor:phase} specifies the windows. We do not establish the required variance bound at low temperature.

\paragraph{Related work.}
The prediction $L_n$ comes from Ghirlanda and Guerra \cite[Sec.~3]{GG}. Contucci and Giardin\`a \cite[Theorem~1]{CG} proved identities for the covariance overlap with temperature averaging. Chatterjee \cite[Theorem~1.2]{Ch} obtained the linear identity at differentiability points of the limiting pressure, including the Edwards--Anderson bond overlap. Theorem~\ref{th:main} uses one scalar discrepancy at finite volume and permits an arbitrary fixed test of the relative spins. In the linear bond case we also estimate the discrepancy itself.

Boursier and Mourrat \cite[Sec.~5]{BM} condition Gaussian data on a sampled configuration and use the Brascamp--Lieb inequality for the conditional law. Conditional curvature with two samples also enters the variance concavity argument in \cite{Variance}. Here the curvature increases with each observation. This limits how quickly one can learn the conditional mean from successive samples. For event probabilities, using the two complementary restrictions of the partition function gives a beta comparison where a single restriction previously gave inverse moment bounds \cite[Theorem~2]{Boundaries}.

\section{How much one observation can explain}

Write $X=(X_e)_{e\in E}$, $m=\av{X}$ and $C=\av{XX^\top}-mm^\top$. Given $\F_n$ the conditional density of $J$ is
\begin{equation}\label{eq:post}
 p_n(J)\ \propto\
 \exp\Big(-\tfrac12\|J\|^2+\beta J\cdot\sum_{i=1}^n X(\sigma^i)\Big) Z(J)^{-n},
 \qquad -\nabla^2\log p_n=I+n\beta^2 C .
\end{equation}

\begin{lemma}\label{lem:step}
Fix the observed spins in $\F_n$. For any square-integrable $U=U(J)$ under $p_n$, observing one more replica explains at most $1/(n+1)$ of its variance. In formulas,
\begin{equation}\label{eq:step}
 \Var(\E[U\mid\F_{n+1}]\mid\F_n)\le\frac{1}{n+1}\Var(U\mid\F_n).
\end{equation}
\end{lemma}
\begin{proof}
For any function $g$ of the next sample, write $\bar g(J)=\av g$. Then $\nabla\bar g=\beta\Cov_{\mu_J}(X,g)$. For each vector $a$,
\[
 (a\cdot\nabla\bar g)^2
 \le\beta^2(a^\top C a)\Var_{\mu_J}g
 \le n^{-1}a^\top(I+n\beta^2 C)a\,\Var_{\mu_J}g .
\]
By the Brascamp--Lieb variance inequality \cite[(1.3)]{CCL} and \eqref{eq:post},
\[
 \Var_{p_n}\bar g
 \le \E_{p_n}[\nabla\bar g^\top(I+n\beta^2 C)^{-1}\nabla\bar g]
 \le n^{-1}\E_{p_n}\Var_{\mu_J}g .
\]
The posterior has Gaussian tails and $\bar g$ is smooth with bounded derivatives. Total variance gives $\Var_{p_n}\bar g\le\Var(g\mid\F_n)/(n+1)$. The conditional covariance of $U$ with $g$ equals its covariance with $\bar g$. Applying Cauchy--Schwarz and taking $g=\E[U\mid\F_{n+1}]$ proves \eqref{eq:step}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Put $F=\E[H_{12}\mid J,\sigma^1]$. Multiplying every replica at each site by a fixed sign and multiplying each coupling by the product of its endpoint signs preserves the joint law. This action is transitive on $\sigma^1$ and preserves all $H_{ij}$, so $\E[F\mid\F_1]=b$. Conditional independence gives
\[
 c=\Cov(H_{12},H_{13})=\Var F,\qquad
 a=\E\Var(H_{12}\mid J,\sigma^1),\qquad d=a-c.
\]
The variance bound on $\bar g$ in the proof of Lemma~\ref{lem:step} at $n=1$, with $g(\tau)=h(\sigma^1\tau)$, gives $c\le a$ after averaging over $\sigma^1$.

The optimal predictor $M_n$ is $\E[F\mid\F_n]$. Write $r_n=\E(F-M_n)^2$. Applying \eqref{eq:step} with $U=F$ and using total variance again,
\[
 r_1=c,\qquad r_{n+1}\ge \frac{n}{n+1}r_n,\qquad r_n\ge c/n .
\]
Given $J,\sigma^1$, the $n-1$ terms in the sum defining $L_n$ are independent with mean $F$. Hence orthogonal projection gives
\[
 \E(M_n-L_n)^2=\E(F-L_n)^2-r_n
 =\frac{c+(n-1)a}{n^2}-r_n
 \le \frac{n-1}{n^2}(a-c).
\]
\end{proof}

\section{An event and its complement}

Suppose $h$ is an indicator and $0<b<1$. Then $F$ is the success probability for an infinite sequence of trials, independent given $J,\sigma^1$. The next theorem compares it with the mixing variable for the prediction $L_n$. We give the analytic statement first.

\begin{theorem}\label{th:beta}
Let $p$ be a positive probability density on $\R^k$, let $0<f<1$ and let $t>0$. Suppose both $p/f^t$ and $p/(1-f)^t$ are finite log-concave functions. Write $u=\E_p f$ and $Z_0\sim\Beta(tu,t(1-u))$. Then
\begin{equation}\label{eq:convex}
 \E_p\phi(f)\le \E\phi(Z_0)
\end{equation}
for every continuous convex $\phi$ on $[0,1]$. At every $t>0$ and $0<u<1$ there is equality for all these functions for a single pair $p,f$.
\end{theorem}

The example giving equality is one dimensional. Take $f(x)=e^x/(1+e^x)$ and $p(x)$ proportional to $e^{tux}/(1+e^x)^t$. Both required quotients are exponentials of affine functions. Substitution gives the asserted beta law. This example concerns the analytic hypotheses of Theorem~\ref{th:beta}.

\begin{proof}
Set $V=-\log p$, $L_1=V/t+\log f$, $L_0=V/t+\log(1-f)$ and $\ell=L_1-L_0$. The two $L_i$ are finite convex functions, and $V=t\log(e^{L_1}+e^{L_0})$. In particular $V$ and $f$ are locally Lipschitz. We prove that for any nondecreasing $g\in C^1[0,1]$,
\begin{equation}\label{eq:stein}
 t\,\Cov_p(f,g(f))\le \E_p[f(1-f)g'(f)] .
\end{equation}

First work on a compact interval $[a,c]$ with the density normalized there and both $L_i$ Lipschitz. For almost every $x,y$, if $y>x$, then
\[
 V'(y)/t=f(y)L_1'(y)+(1-f(y))L_0'(y)
 \ge L_0'(x)+f(y)\ell'(x).
\]
The inequality reverses for $y<x$. Let $Y$ have density $p$, let $D$ be its distribution function, and set $H(x)=\Cov(f(Y),\mathbf1_{\{Y>x\}})$. Multiply by $\mathbf1_{\{y>x\}}-(1-D(x))$ and integrate against $p(y)$. The inequality now has the same direction on both sides of $x$. Since $V'p=-p'$,
\[
 t\ell'(x)H(x)\le p(x)-D(x)p(c)-(1-D(x))p(a)\le p(x).
\]
Multiply by $f(x)(1-f(x))g'(f(x))$ and integrate in $x$. The left side integrates to $t\Cov_p(f,g(f))$, by $f'=f(1-f)\ell'$ and the fundamental theorem of calculus applied to $g\circ f$. This proves \eqref{eq:stein} on the interval. The proof needs no monotonicity of $f$.

To pass to $\R^k$, suppose \eqref{eq:stein} fails. Put $q=t(f-u)g(f)-f(1-f)g'(f)$ and choose $0<\epsilon<\E_p q$. For $N>t\|g\|_\infty$, both continuous integrable functions
\[
 p\big(q-\epsilon\pm N(f-u)\big)
\]
have positive integrals. The localization lemma of Lov\'asz and Simonovits in the form \cite[Lemma~2.1]{KLS} gives a segment on which both integrals remain positive with a common weight, a nonnegative affine function to power $k-1$. Normalize this weight times the restricted density $p$, denote expectation by $\E_*$ and put $u_*=\E_* f$. Then
\[
 \E_*q>\epsilon+N|u_*-u|.
\]
The interval proof still applies. The weight adds a convex function to each $L_i$ on the interior. Trim the endpoints first and pass to the limit by boundedness of the integrands in \eqref{eq:stein}. A point mass satisfies \eqref{eq:stein} directly. Thus $\E_*q\le t\|g\|_\infty |u_*-u|$, a contradiction.

Finally let $\phi$ be a convex polynomial, and let $w$ be the density of $Z_0$. Use the beta Stein equation \cite[(6), Lemma~3.1]{GR},
\begin{equation}\label{eq:betaStein}
 x(1-x)G'(x)-t(x-u)G(x)=\phi(x)-\E\phi(Z_0).
\end{equation}
It has a polynomial solution. On polynomials of degree at most $j-1$ the operator on the left maps into the centered polynomials of degree at most $j$, since $(x(1-x)w)'=t(u-x)w$. Its leading multiplier in degree $i$ is $-(i+t)$, giving bijectivity by dimension for $j\ge1$.

For fixed $x\in(0,1)$, the convex function of $z$ given by
\[
 \phi(z)-\E\phi(Z_0)+t(z-u)G(x)
\]
has integral zero against $w$ on each side of $x$. This follows by integrating \eqref{eq:betaStein} in divergence form up to $x$ and using the same derivative of $z(1-z)w(z)$. By Jensen it is nonpositive at the two conditional means, hence also at $x$. Thus $G'(x)\le0$. Apply \eqref{eq:stein} to $-G$ to obtain \eqref{eq:convex}. The Bernstein polynomials of a continuous convex function converge uniformly and are convex, since their second derivatives are nonnegative combinations of second differences.
\end{proof}

\begin{corollary}\label{cor:event}
For an event $h$ with $0<b<1$, condition on the first $n$ replicas. Then $F$ is dominated in convex order by $\Beta(nM_n,n(1-M_n))$. The next two bounds are unconditional. With $\mathrm B$ the beta integral,
\begin{equation}\label{eq:event}
 \E F^{-s}\le\frac{\mathrm B(b-s,1-b)}{\mathrm B(b,1-b)}
 \qquad(0<s<b).
\end{equation}
For every $k\ge1$, the law of $(H_{12},\ldots,H_{1,k+1})$ is within $2\sqrt{kd}$ in total variation of the mixture obtained by drawing a common $\Beta(b,1-b)$ success probability and then running $k$ independent Bernoulli trials.
\end{corollary}
\begin{proof}
At fixed observations write $F=Z_A/Z$ where $A$ is the set of configurations that give success with $\sigma^1$. Both $A$ and its complement are nonempty by full support and the relative-spin form of $h$. The quotient $p_n/F^n$ replaces $Z$ in \eqref{eq:post} by $Z_A$, whose logarithm is convex. The complement works identically. Apply Theorem~\ref{th:beta} and use $M_1=b$ and the tests $(x+\epsilon)^{-s}$ with $\epsilon\downarrow0$ for \eqref{eq:event}.

In the beta mixture the next success probability after $n-1$ trials is $L_n$, by multiplying the beta density by the Bernoulli likelihood. Under the spin law the corresponding probability given those trials is $M_n$ averaged conditionally on the trials. The difference therefore has expected absolute value at most $\sqrt{(n-1)d}/n$ by \eqref{eq:prediction}. To bound total variation, replace the transition probabilities one at a time, starting from the last trial. Each replacement costs at most this expected difference because the preceding trials still follow the spin law. Summing gives the bound.
\end{proof}

\section{Link overlaps at every temperature}\label{sec:link}

For a deterministic real vector $w=(w_e)_{e\in E}$ take
\[
 H_{ij}=\sum_e w_e X_e(\sigma^i)X_e(\sigma^j),\quad
 U=\sum_e w_e J_e X_e(\sigma^1),\quad
 S_w=\sum_e w_e m_e^2 .
\]
The following identities separate a fluctuation at fixed disorder from a fluctuation across disorder.

\begin{theorem}\label{th:link}
For these tests,
\begin{align}
 n\beta(M_n-L_n)&=-\E[U-\E U\mid\F_n],\label{eq:score}\\
 0\le d&=\sum_{e,f}w_e w_f\,\E C_{ef}^2-\Var S_w
   =\frac{\|w\|^2-\Var U}{\beta^2}\le\frac{\|w\|^2}{\beta^2}.
 \label{eq:variance}
\end{align}
Moreover, for $x>0$ and $w\ne0$,
\begin{equation}\label{eq:tail}
 \Pr\left\{\sup_{n\ge1} n|M_n-L_n|\ge x\right\}
 \le 2\exp\left(-\frac{\beta^2 x^2}{2\|w\|^2}\right).
\end{equation}
\end{theorem}

For the mean over any $m_0$ bonds, $\|w\|^2=1/m_0$. In particular the prediction bound holds for a deterministic subregion of a larger sample. It makes no assertion for a region chosen after seeing the couplings.

\begin{proof}
The score $\nabla\log p_n$ has posterior mean zero by \eqref{eq:post} and Gaussian decay. Take its scalar product with $(w_e X_e(\sigma^1))_e$. This gives
\[
 \E[U\mid\F_n]
   =\beta\left(\sum_e w_e+\sum_{j=2}^n H_{1j}-n M_n\right).
\]
At $n=1$ this gives $\E U=\beta(\sum_e w_e-b)$. Subtract to obtain \eqref{eq:score}. Multiply the case $n=2$ by $H_{12}-b$ and take expectations to get $\Cov(U,H_{12})=\beta d$.

Gaussian integration by parts with one replica gives
\[
 \E U^2=\|w\|^2+\beta\,\E\left[U\left(\sum_e w_e-H_{12}\right)\right].
\]
Indeed, differentiating $U$ at fixed spins gives the first term, while differentiating their Gibbs mass gives the factor $\beta(X_e(\sigma^1)-m_e)$. Thus $\Var U=\|w\|^2-\beta^2 d$. To identify the other difference, conditional independence gives $\Cov(H_{12},H_{34})=\Var S_w$. Expanding the square of $C_{ef}$ gives
\[
 \sum_{e,f}w_e w_f\,\E C_{ef}^2
 =\E[H_{12}^2-2H_{12}H_{13}+H_{12}H_{34}]
 =d+\Var S_w.
\]
This is the usual four-replica combination for the squared connected correlation \cite[Eq.~(35)]{APR}. Theorem~\ref{th:main} gives the sign.

Given $\F_1$, the logarithm of the moment generating function of $U$ has second derivative at most $\|w\|^2$ everywhere. Indeed an exponential tilt by $U$ adds a linear term to the log density in \eqref{eq:post}, so Brascamp--Lieb applied to $U$ bounds its tilted variance by $\|w\|^2$. The conditional mean is constant. Consequently
\[
 \E e^{s(U-\E U)}\le e^{s^2\|w\|^2/2}\qquad(s\in\R).
\]
Apply the maximal inequality to the nonnegative submartingale $\exp(s\,\E[U-\E U\mid\F_n])$, whose expectations obey this same bound by Jensen. Optimizing for both signs of $s$ gives \eqref{eq:tail} on any finite horizon. Pass to increasing horizons and then let the threshold approach $x$ from below.
\end{proof}

\subsection{A disorder variance test in two dimensions}

Take the free nearest-neighbor square of side $L$, and write $R=L^{-2}\sum_i\sigma_i^1\sigma_i^2$. For an integer $s\ge1$, tile the plane by translates of $[1,s]^2$ by $s\mathbb Z^2$ and retain tiles $A$ meeting the square. Orient edges up and right and let $I_A$ consist of edges with tail in the concentric square of side $3s$, including only edges of the graph. Put
\[
 B_L(s)=\frac{1}{L^2}\sum_A\Var\left(\sum_{e\in I_A}m_e^2\right).
\]

\begin{corollary}\label{cor:phase}
If
\begin{equation}\label{eq:test}
 \liminf_{s\to\infty}\frac{\limsup_{L\to\infty}B_L(s)}{(\log s)^3}<\infty,
\end{equation}
then $\E R^2\to0$. Conversely, on any volume sequence with $\E R^2$ bounded away from zero, the ratio in \eqref{eq:test} tends to infinity with $s$ when the inner limit superior is along that sequence.
\end{corollary}
\begin{proof}
Let $D_L(s)$ be $L^{-2}$ times the sum of $C_{ef}^2$ over ordered edge pairs at minimum endpoint sup distance at most $s$. For $s\ge3$ each pair counted at $s-2$ has tails at distance at most $s$, so belongs to some $I_A\times I_A$. Each edge occurs in at most nine sets. Applying \eqref{eq:variance} to their indicators gives
\[
 \E D_L(s-2)\le B_L(s)+18/\beta^2,\qquad
 B_L(s)\le9\,\E D_L(3s).
\]
For the second inequality the tails within a set are at distance at most $3s$. Jensen now gives $\E\sqrt{D_L(s-2)}\le\sqrt{B_L(s)+18/\beta^2}$. The first test in \cite[Theorem~6]{Site} gives both conclusions.
\end{proof}

The two comparisons identify the scale of the disorder variance with that of the mean sum of squared covariances, up to a bounded term and a change of radius. The sufficient condition on the mean is stronger than a condition on the mean square root alone.

\subsection{Why the test matters}

For the ordinary link overlap $Q_{ij}=|E|^{-1}\sum_e X_e(\sigma^i)X_e(\sigma^j)$, \eqref{eq:variance} gives $d\to0$ as the free squares grow. This conclusion need not survive a fixed Borel function applied before passing to the limit.

\begin{theorem}\label{th:borel}
There exists a Borel $\psi:[-1,1]\to\{-1,1\}$ such that at every fixed $0<\beta<\infty$, along prime side lengths, $d$ for $H_{ij}=\psi(Q_{ij})$ tends to one.
\end{theorem}
\begin{proof}
For prime side $p\ge5$ put $m_0=2p(p-1)$ and write $Q_{12}=1-2k/m_0$, where $k$ counts disagreeing bonds. Process the primes in increasing order, assigning $\psi(1-2k/m_0)=(-1)^k$ for $0\le k\le m_0$ only at previously unassigned points. Use $1$ elsewhere. This gives a Borel function, since only countably many values are specified. An earlier assignment has reduced denominator prime to $p$, so a conflict requires $p\mid k$.

On one side choose at least $c p$ nonadjacent noncorner sites. Call one good if all three incident couplings have absolute value at most one. These events are independent and have constant positive probability. With probability tending to one there are at least $c'p$ good sites. Given $J$, replica two and replica one off the chosen sites, the remaining spins are independent. At a good site either sign has probability at least $\epsilon=(1+e^{6\beta})^{-1}$. Its two choices change the disagreement count by an absolute difference of $1$ or $3$. At least half the good sites have the same such difference $a$.

For a site with probability $u$ of one choice, its contribution to the characteristic function at $2\pi j/p$ has squared modulus $1-4u(1-u)\sin^2(\pi aj/p)$. Thus on the event of enough good sites, Fourier inversion modulo $p$ bounds the conditional probability of $p\mid k$ by
\[
 \frac1p\sum_{j=0}^{p-1}\exp\big(-c_\beta p\sin^2(\pi j/p)\big)=O_\beta(p^{-1/2}),
\]
since multiplication by $a$ permutes the residues and $\sin(\pi j/p)\ge2\min(j,p-j)/p$. Consequently $\psi(Q_{12})=(-1)^k$ with probability tending to one.

Let $\tau(\sigma)$ be the product of spins at odd-degree sites. Multiplying all the bond products gives $(-1)^k=\tau(\sigma^1)\tau(\sigma^2)$. Conditioning off the chosen sites shows that $|\av{\tau}|$ is at most $(1-2\epsilon)$ raised to the number of good sites. Hence $s=\E\av{\tau}^2\to0$. With $W_{ij}=\tau(\sigma^i)\tau(\sigma^j)$ we have $\E W_{12}=\E W_{12}W_{13}=s$ and $W_{12}^2=1$. Its discrepancy is $(1-s)^2$. Replacing $W$ by the bounded test $\psi(Q)$ changes this by $o(1)$.
\end{proof}

The example uses arithmetic information in the finite overlap values. It leaves open the behavior of continuous nonlinear tests and does not challenge identities formulated for a limiting overlap law.

\end{document}